\documentclass[11pt]{article}
\usepackage[T1]{fontenc}
\usepackage[type1]{newpxtext}
\usepackage{amsmath,amsthm,amssymb,mathtools}
\usepackage{newpxmath}
\usepackage[letterpaper,textwidth=5.86in,textheight=8.9in,left=0.77in,marginparsep=0.16in,marginparwidth=1.41in]{geometry}
\usepackage{xcolor,microtype,needspace,tikz,etoolbox}
\usetikzlibrary{calc,arrows.meta,decorations.markings}
\makeatletter
\def\SourceSansPro@scale{.92}
\makeatother

\DeclareFontSeriesDefault[sf]{bf}{b}
\usepackage[hidelinks,bookmarksnumbered,bookmarksopen,bookmarksopenlevel=1]{hyperref}
\usepackage{leannote}
\newcommand{\primertitle}{A First Lesson in Arithmetic Tensor Geometry}
\newcommand{\primerauthor}{Robert R. MacGregor}
\newcommand{\primerdate}{21 December 2026}
\newcommand{\primerlicense}{\href{https://creativecommons.org/licenses/by/4.0/}{CC BY 4.0}}
\hypersetup{pdftitle={\primertitle},pdfsubject={One bit at three points},pdfauthor={\primerauthor}}
\newlength{\footerspan}
\newcommand{\credit}[2]{\hyperlink{cite.#1}{#2}}
\makeatletter
\newcommand{\ps@lesson}{\let\@oddhead\@empty\let\@evenhead\@empty
  \def\@oddfoot{\normalfont\small
    \rlap{\makebox[\footerspan][s]{\primerauthor\hfill
        v2\enspace\textperiodcentered\enspace\primerdate\enspace\textperiodcentered\enspace\primerlicense}}\hfil\thepage\hfil}\let\@evenfoot\@oddfoot}
\makeatother
\newcommand{\aside}[1]{\leannoteexplain{#1}}

\newcommand{\firstnote}[1]{\begingroup\setlength{\parindent}{0pt}\leannoteexplain{#1}\endgroup\ignorespaces}
\newlength{\plateskip}
\newcommand{\plate}[1]{\par\addvspace{\plateskip}\noindent\makebox[\linewidth][c]{#1}\par\addvspace{\plateskip}}

\newcommand{\norm}[1]{\lVert #1\rVert}
\newcommand{\atsource}{https://github.com/openai/math/blob/main/preprints/Arithmetic-tensor-geometry-December-11-2026/paper.pdf}
\newcommand{\eusource}{https://github.com/openai/math/blob/main/preprints/Euclidean-geometry-in-the-asymptotic-spectrum-of-tensors-November-24-2026/paper.pdf}
\definecolor{ink}{gray}{.09}
\definecolor{guide}{gray}{.434}
\colorlet{wash}{black!6}
\tikzset{
  primer/.style={x=1pt,y=1pt,line cap=round,line join=round,text=ink,
    every node/.style={font=\fontsize{10}{11}\selectfont,inner sep=2.25pt,outer sep=0pt}},
  given/.style={draw=guide,line width=.52pt},
  edge/.style={draw=ink,line width=.72pt},
  wire/.style={draw=ink,line width=1.28pt},
  project/.style={given,dash pattern=on 2.2pt off 1.9pt},
  through/.style={edge,dash pattern=on 4pt off 2.6pt},
  direction/.style={-{Stealth[length=5.6pt,width=4.5pt]}},
  travel/.style={wire,direction},
  turn/.style={edge,direction},
  trail/.style={postaction={decorate},decoration={markings,
    mark=at position .55 with {\arrow{Stealth[length=5.6pt,width=4.5pt]}}}},
  base/.style={below,text height=7.1pt,text depth=1.4pt,inner ysep=3.7pt},
  smalltag/.style={font=\fontsize{8.5}{9.5}\selectfont,inner sep=1.35pt}
}
\newcommand{\PanelSpan}{\path (-52,0)--(340,0);}
\newcommand{\vertexdot}[1]{\fill[ink] (#1) circle[radius=1.8pt];}
\newcommand{\markpt}[3]{\vertexdot{#1}\node[#2] at (#1) {$#3$};}
\newcommand{\rulertick}[1]{\draw[edge] (#1)++(0,-3.4)--++(0,6.8);}
\newcommand{\included}[1]{\fill[ink] (#1) circle[radius=2.55pt];}
\newcommand{\excluded}[1]{\filldraw[edge,fill=white] (#1) circle[radius=2.55pt];}
\newcommand{\entryring}[2][7pt]{\draw[edge] (#2) circle[radius=#1];}
\newcommand{\points}[1]{\coordinate (A) at ({-.5*#1},0);
  \coordinate (B) at (0,{.8660254*#1});
  \coordinate (C) at ({.5*#1},0);
  \coordinate (O) at (0,{.2886751*#1});}
\newcommand{\atpoints}[3]{\markpt{A}{below left}{#1}\markpt{B}{above}{#2}\markpt{C}{below right}{#3}}
\newcommand{\letters}{\atpoints{A}{B}{C}}
\newcommand{\readings}[3]{\atpoints{A{=}#1}{B{=}#2}{C{=}#3}}
\newcommand{\SmallTable}[2]{\begin{scope}[shift={(#1,0)}]
  \node at (0,47) {\(B\)};
  \node at (-46,0) {\(A\)};
  \foreach \j in {0,1}{
    \node at ({-12+24*\j},33) {\(\j\)};
    \node at (-34,{12-24*\j}) {\(\j\)};
  }
  \foreach \row/\col in {0/0,0/1,1/0,1/1}{
    \pgfmathtruncatemacro{\hit}{(\row==\col) && ((#2==2) || (\row==#2))}
    \ifnum\hit=1
      \fill[wash] ({24*\col-24},{-24*\row}) rectangle ++(24,24);
      \node at ({24*\col-12},{12-24*\row}) {\(1\)};
    \else
      \node[guide] at ({24*\col-12},{12-24*\row}) {\(0\)};
    \fi
  }
  \draw[given] (0,-24)--(0,24) (-24,0)--(24,0);
  \draw[edge] (-24,-24) rectangle (24,24);
  \ifnum#2=1 \entryring{-12,12}\fi
  \ifnum#2<2 \node[base] at (0,-28) {\(C=#2\)};\fi
\end{scope}}
\newcommand{\CubePoints}[1]{\foreach \a in {0,1}\foreach \b in {0,1}\foreach \c in {0,1}{
    \coordinate (t\a\b\c) at ({#1*(\b+.4*(1-\c))},{#1*(1-\a+.3*(1-\c))});
  }}
\newcommand{\CubeRim}[1]{\draw[#1] (t001)--(t000)--(t010)--(t110)--(t111)--(t101)--cycle
            (t001)--(t011)--(t111) (t011)--(t010);}
\newcommand{\CubeEdges}[1]{\draw[project] (t000)--(t100)--(t110) (t100)--(t101);
  \CubeRim{#1}}
\newcommand{\CubeScore}[2]{\ifnum#2=0
    \node[inner sep=0pt,minimum size=11.5pt,fill=white,text=guide] at (#1) {\(0\)};
  \else
    \node[inner sep=0pt,minimum size=13pt,fill=wash] at (#1) {\(#2\)};
  \fi}
\newcommand{\MixedZeros}{\foreach \j in {001,010,011,100,101,110}{\CubeScore{t\j}{0}}}
\newcommand{\IndexMarks}{\MixedZeros
  \foreach \j in {000,111}{\CubeScore{t\j}{1}}}
\newcommand{\IndexCube}[1]{\CubePoints{#1}\CubeEdges{edge}\IndexMarks}
\pgfmathsetmacro{\triRadius}{42}
\pgfmathsetmacro{\unitHalf}{\triRadius*sqrt(3)/2}
\newcommand{\CutCorner}[1]{\begin{scope}
    \ifnum#1=-30
      \clip (-47,-50) rectangle (10,48);
    \else
      \clip (10,-50) rectangle (47,48);
    \fi
    \fill[black!11] (A)--(B)--(C)--cycle;
  \end{scope}}
\newcommand{\Turning}{\begin{tikzpicture}[primer]
 \foreach \x/\ang/\amin/\amax/\pa/\pb/\pc in
   {0/0/A/C/below left/above/below right,144/-30/A/B/left/above right/below right,288/-60/A/B/above left/above right/below right}{
   \begin{scope}[shift={(\x,0)}]
     \coordinate (A) at ({210+\ang}:\triRadius pt);
     \coordinate (B) at ({90+\ang}:\triRadius pt);
     \coordinate (C) at ({330+\ang}:\triRadius pt);
     \coordinate (R) at (0,-57);
     \draw[given] (0,0) circle[radius=\triRadius pt];
     \draw[given] (-55,-57)--(55,-57);
     \ifnum\ang=-30 \def\drops{A,C}\else \def\drops{A,B,C}\fi
     \foreach \v in \drops {\draw[project] (\v)--(\v |- R);}
     \draw[wire] (\amin |- R)--(\amax |- R);
     \ifnum\ang<0
       \coordinate (old) at ({120+\ang}:\triRadius pt);
       \draw[turn,line width=.9pt] (old) arc[start angle={120+\ang},end angle={96+\ang},radius=\triRadius pt];
     \fi
     \draw[edge] (A)--(B)--(C)--cycle;
     \markpt{A}{\pa}{A}\markpt{B}{\pb}{B}\markpt{C}{\pc}{C}
     \foreach \v in \drops {\rulertick{\v |- R}}
     \node[base,yshift=-3pt] at (A |- R) {\(A\)};
     \ifnum\ang=-30
       \node[base,yshift=-3pt] at (B |- R) {\(B,C\)};
     \else
       \node[base,yshift=-3pt] at (B |- R) {\(B\)};
       \node[base,yshift=-3pt] at (C |- R) {\(C\)};
     \fi
   \end{scope}
 }
\end{tikzpicture}}
\newcommand{\cornercut}[3]{\coordinate (L) at ($(#1)!.38!(#2)$);
  \coordinate (R) at ($(#1)!.38!(#3)$);
  \fill[wash] (L)--(#1)--(R)--cycle;}
\newcommand{\cutstroke}{\draw[through] ($(L)!-10pt!(R)$)--($(R)!-10pt!(L)$);}
\newcommand{\BlockAt}[3]{\begin{scope}[shift={(#1,#2)},name prefix=block-]
    \CubePoints{32}
    \def\lettervalue{#3}\def\absent{0}
    \ifx\lettervalue\absent
      \CubeRim{given}
      \node[text=guide,font=\normalsize] at (16,16) {\(0\)};
    \else
      \fill[black!12] (t001)--(t000)--(t010)--(t110)--(t111)--(t101)--cycle;
      \CubeRim{edge}
      \node[font=\normalsize] at (16,16) {\(#3\)};
    \fi
  \end{scope}}
\newcommand{\BackBlocks}[2]{\begin{scope}[shift={(#1,0)}]
    \BlockAt{0}{47}{#2}
    \BlockAt{50}{47}{0}
    \BlockAt{0}{0}{0}
    \BlockAt{50}{0}{0}
  \end{scope}}
\newcommand{\FrontBlocks}[2]{\begin{scope}[shift={(#1,0)}]
    \BlockAt{0}{47}{0}
    \BlockAt{50}{47}{0}
    \BlockAt{0}{0}{0}
    \BlockAt{50}{0}{#2}
  \end{scope}}
\newcommand{\Assembled}[3]{\begin{scope}[shift={(#1,2.7)}]
    \CubePoints{64}
    \CubeEdges{given}
    \draw[given] (0,32)--(64,32)--(89.6,51.2)
             (32,0)--(32,64)--(57.6,83.2)
             (12.8,73.6)--(76.8,73.6)--(76.8,9.6);
    \draw[project] (12.8,9.6)--(12.8,41.6) (12.8,9.6)--(44.8,9.6)
        (25.6,51.2)--(89.6,51.2) (57.6,19.2)--(57.6,83.2);
    \BlockAt{12.8}{41.6}{#2}
    \BlockAt{32}{0}{#3}
  \end{scope}}
 \newcommand{\QuestionTriangle}{%
\makebox[\marginparwidth][c]{%
\begin{tikzpicture}[primer,baseline={([yshift=5pt]B)},every node/.append style={font=\normalsize}]
  \coordinate (A) at (-38,0);
  \coordinate (B) at (38,0);
  \coordinate (C) at (0,{-38*sqrt(3)});
  \fill[black!12] (A)--(B)--(C)--cycle;
  \markpt{A}{above=3pt}{A}\markpt{B}{above=3pt}{B}\markpt{C}{below=3pt}{C}
\end{tikzpicture}}}

\newcommand{\MarkPairs}{2/0/0/1,3/0/1/0,4/1/1/1,5/1/0/0}
\newcommand{\EndMarks}[1]{\ifnum#1>0 \draw[edge] (-38,0)--(38,0);\fi
  \foreach \u/\v in {-38/A,38/B}{
    \vertexdot{\u,0}
    \node[above=3pt] at (\u,0) {\(\v\)};
  }
  \foreach \step/\r/\c/\v in \MarkPairs{
    \ifnum#1=\step
      \ifnum\step=2
        \node[left=4pt,inner xsep=1pt] at (-38,0) {\(0\) or \(1\)};
        \node[right=4pt,inner xsep=1pt] at (38,0) {\(0\) or \(1\)};
      \else
        \ifnum\step=4
           \node[inner sep=0pt,minimum size=13pt,fill=black!12] at (-49,0) {\(\r\)};
           \node[guide] at (49,0) {\(\c\)};
        \else
           \node[guide] at (-49,0) {\(\r\)};
           \node[inner sep=0pt,minimum size=13pt,fill=black!12] at (49,0) {\(\c\)};
        \fi
      \fi
    \fi}}
\newcommand{\TwoPoints}{\begin{tikzpicture}[primer]
  \path (-67.5,0)--(355.5,0);
  \foreach \x/\k in {0/0,144/1,288/2}{
    \begin{scope}[shift={(\x,0)}]\EndMarks{\k}\end{scope}
  }
\end{tikzpicture}}

\newcommand{\PairTable}[1]{\node at (-46,0) {\(A\)};
  \foreach \j in {0,1}\node at (-34,{12-24*\j}) {\(\j\)};
  \ifnum#1>0
    \node at (0,46) {\(B\)};
    \foreach \j in {0,1}\node at ({-12+24*\j},33) {\(\j\)};
  \fi
  \foreach \step/\r/\c/\v in \MarkPairs{
    \ifnum#1<\step\else
      \begin{scope}[shift={({24*\c-12},{12-24*\r})}]
        \ifnum\v=1 \fill[wash] (-12,-12) rectangle (12,12);\fi
        \ifnum\v=0 \node[guide] at (0,0) {\(0\)};\else \node at (0,0) {\(1\)};\fi
        \ifnum#1=\step \entryring{0,0}\fi
      \end{scope}
    \fi
  }
  \draw[given] (-24,0)--(24,0);
  \ifnum#1>0 \draw[given] (0,-24)--(0,24);\fi
  \draw[edge] (-24,-24) rectangle (24,24);}
\newcommand{\EnterScores}{\begin{tikzpicture}[primer]
  \PanelSpan
  \foreach \x/\k in {0/0,144/1,288/2}{
    \begin{scope}[shift={(\x,0)}]\PairTable{\k}\end{scope}
  }
\end{tikzpicture}}

\newcommand{\ChangeEnds}{\begin{tikzpicture}[primer]
  \PanelSpan
  \foreach \x/\k in {0/3,144/4,288/5}{
    \begin{scope}[shift={(\x,0)}]
      \begin{scope}[shift={(0,65)}]\EndMarks{\k}\end{scope}
      \PairTable{\k}
      \ifcase\k\or\or\or
        \draw[given,direction] (-7,12)--(4,12);
      \or
        \draw[given,direction] (12,7)--(12,-4);
      \or
        \draw[given,direction] (7,-12)--(-4,-12);
      \fi
    \end{scope}
  }
\end{tikzpicture}}

\newcommand{\ChooseSquares}{\begin{tikzpicture}[primer]
  \PanelSpan
  \SmallTable{0}{2}
  \SmallTable{144}{0}
  \SmallTable{288}{1}
  \entryring{132,12}
  \node[base] at (0,-28) {\(A\) and \(B\) agree};
\end{tikzpicture}}

\newcommand{\FoldCube}{\begin{tikzpicture}[primer]
  \PanelSpan
  \foreach \x in {0,144,288}{
    \begin{scope}[shift={(\x,0)}]
      \ifnum\x=0
        \foreach \i/\j in {-32/0,32/1}{
          \begin{scope}[shift={(\i,0)}]
            \draw[given] (-22,9) rectangle (22,53) (-22,31)--(22,31) (0,9)--(0,53);
            \foreach \a in {0,1}\foreach \b in {0,1}{
              \pgfmathtruncatemacro{\hit}{(\a==\b) && (\a==\j)}
              \ifnum\hit=1
                \fill[wash] ({22*\b-21.6},{31.4-22*\a}) rectangle ++(21.2,21.2);
                \node at ({22*\b-11},{42-22*\a}) {\(1\)};
              \else
                \node[guide] at ({22*\b-11},{42-22*\a}) {\(0\)};
              \fi
            }
            \ifnum\j=1 \entryring{-11,42}\fi
            \node[base] at (0,6) {\(C=\j\)};
          \end{scope}
        }
      \else
        \begin{scope}[shift={(-33.6,0)}]
          \CubePoints{48}
          \ifnum\x=144
            \draw[given] (t000)--(t010)--(t110)--(t100)--cycle;
            \draw[edge] (t001)--(t011)--(t111)--(t101)--cycle;
            \node[guide,right=7pt] at (t010) {\(C=0\)};
            \node[left=7pt] at (t101) {\(C=1\)};
          \else
            \CubeEdges{edge}
          \fi
          \IndexMarks
          \entryring{t001}
          \ifnum\x=288 \node[left=10pt] at (t001) {\(001\)};\fi
        \end{scope}
      \fi
    \end{scope}
  }
\end{tikzpicture}}

\newcommand{\CommonBits}{\begin{tikzpicture}[primer]
  \PanelSpan
  \foreach \x/\a/\b/\c/\score in {0/0/0/1/0,144/0/0/0/1,288/1/1/1/1}{
    \begin{scope}[shift={(\x,0)}]
      \points{56}
      \draw[project] (A)--(B)--(C)--cycle;
      \readings{\a}{\b}{\c}
      \ifnum\x=0
        \draw[turn] ($(O)+(190:38pt)$) arc[start angle=190,end angle=113,radius=38pt];
        \draw[turn] ($(O)+(67:38pt)$) arc[start angle=67,end angle=-10,radius=38pt];
      \fi
      \node[base] at (0,-14) {\(\a\b\c\) scores \(\score\)};
    \end{scope}
  }
\end{tikzpicture}}

\newcommand{\WirePair}[2]{\draw[wire] (A)--(B)--(C);
  \foreach \x/\v in {-1/#1,1/#2}{
    \node at ({\x*19},19) {\(\v\)};
    \node at ({\x*7.5},39) {\(\v\)};
  }}
\newcommand{\JoinAtB}{\begin{tikzpicture}[primer]
  \PanelSpan
  \points{72}
  \draw[project] (C)--(A);
  \WirePair{i}{j}\letters
  \draw[turn] (53,32)--(87,32);
  \begin{scope}[shift={(144,24)}]
    \fill[wash] (-24,0) rectangle (0,24) (0,-24) rectangle (24,0);
    \draw[given] (0,-24)--(0,24) (-24,0)--(24,0);
    \draw[edge] (-24,-24) rectangle (24,24);
    \node at (-46,0) {\(i\)};\node at (0,46) {\(j\)};
    \foreach \i in {0,1}{
      \node at (-34,{12-24*\i}) {\(\i\)};
      \node at ({-12+24*\i},34) {\(\i\)};
      \foreach \j in {0,1}{
        \ifnum\i=\j \node at ({24*\j-12},{12-24*\i}) {\(1\)};
        \else \node[guide] at ({24*\j-12},{12-24*\i}) {\(0\)};\fi
      }
    }
  \end{scope}
  \draw[turn] (196,32)--(232,32);
  \begin{scope}[shift={(288,0)}]
    \points{72}
    \draw[project] (A)--(B)--(C)--cycle;
    \readings{i}{i}{i}
  \end{scope}
  \node[base] at (0,-17) {Two wires};
  \node[base] at (144,-17) {Keep \(i=j\) at \(B\)};
  \node[base] at (288,-17) {One shared bit};
\end{tikzpicture}}
\newcommand{\AddWire}{\begin{tikzpicture}[primer]
  \PanelSpan
  \foreach \x in {0,144,288}{
    \begin{scope}[shift={(\x,0)}]
      \points{72}
      \WirePair{0}{1}
      \ifnum\x=0 \draw[project] (A)--(C);\else
        \draw[wire] (A)--(C);
        \node at (-14,6.7) {\(0\)};\node at (14,6.7) {\(0\)};
      \fi
      \ifnum\x=288
        \draw[turn] ($(O)+(190:47pt)$) arc[start angle=190,end angle=114,radius=47pt];
        \draw[turn] ($(O)+(66:47pt)$) arc[start angle=66,end angle=-10,radius=47pt];
        \readings{00}{01}{10}
      \else \letters \fi
    \end{scope}
  }
\end{tikzpicture}}

\newcommand{\AxisKey}{\makebox[\marginparwidth][c]{\begin{tikzpicture}[primer,every node/.append style={smalltag}]
  \draw[turn] (0,0)--(32,0) node[right=1pt] {\(B\)};
  \draw[turn] (0,0)--(0,-32) node[below=1pt] {\(A\)};
  \draw[turn] (0,0)--(-25.6,-19.2) node[left=1pt] {\(C\)};
  \vertexdot{0,0}
\end{tikzpicture}}}

\newcommand{\LabelsAtB}{\makebox[\marginparwidth][c]{\begin{tikzpicture}[primer,every node/.append style={smalltag}]
  \node at (0,16) {Marks at \(B\)};
  \fill[wash] (-41,-7) rectangle (-20.5,7) (20.5,-7) rectangle (41,7);
  \foreach \x in {-20.5,0,20.5}\draw[given] (\x,-7)--(\x,7);
  \draw[edge] (-41,-7) rectangle (41,7);
  \node at (-30.75,0) {\(00\)};
  \node[guide] at (-10.25,0) {\(01\)};
  \node[guide] at (10.25,0) {\(10\)};
  \node at (30.75,0) {\(11\)};
  \draw[turn] (-30.75,-10)--(-10.25,-27);
  \draw[turn] (30.75,-10)--(10.25,-27);
  \draw[edge,fill=wash] (-20.5,-44) rectangle (20.5,-30);
  \draw[given] (0,-44)--(0,-30);
  \node at (-10.25,-37) {\(0\)};
  \node at (10.25,-37) {\(1\)};
\end{tikzpicture}}}
 \newcommand{\MakeShadow}{\begin{tikzpicture}[primer]
  \foreach \i in {0,1,2}{
    \begin{scope}[shift={({144*\i},0)}]
      \pgfmathsetmacro{\fullunit}{2*\unitHalf}\points{\fullunit}
      \coordinate (R) at (0,-22);
      \draw[given] (-55,-22)--(55,-22); \draw[project] (A)--(A |- R);
      \draw[given] ($(A |- R)+(0,5)$)--++(5,0)--++(0,-5);
      \ifnum\i>0 \draw[project] (B)--(B |- R) (C)--(C |- R);\fi
      \ifnum\i=2 \draw[wire] (A |- R)--(C |- R);\fi
      \draw[edge] (A)--(B)--(C)--cycle;
      \markpt{A}{above left}{A}\markpt{B}{above}{B}\markpt{C}{above right}{C}
      \ifnum\i=0 \def\drops{A}\else\def\drops{A,B,C}\fi
      \foreach \v in \drops {\rulertick{\v |- R}\node[base,yshift=-3pt] at (\v |- R) {\(\v\)};}
    \end{scope}
  }
\end{tikzpicture}}

\newcommand{\ShowTriangleTurn}[1]{%
  \ifnum#1<0
    \draw[turn,line width=.9pt] ({120+#1}:52pt) arc[start angle={120+#1},end angle={94+#1},radius=52pt];
  \fi}

\newcommand{\TwoWays}{\begin{tikzpicture}[primer]
  \PanelSpan
  \foreach \x/\ang/\pa/\pb/\pc in
    {0/0/above left/above/above right,144/-30/above left/right/right,288/-60/above left/right/left}{
    \begin{scope}[shift={(\x,0)}]
      \coordinate (A) at ({210+\ang}:\triRadius pt);
      \coordinate (B) at ({90+\ang}:\triRadius pt);
      \coordinate (C) at ({330+\ang}:\triRadius pt);
      \coordinate (R) at (0,-57);
      \coordinate (S) at (0,-76);
      \ifnum\ang=0 \def\finish{C}\else \def\finish{B}\fi
      \ifnum\ang=-30 \def\drops{A,C}\else \def\drops{A,B,C}\fi
      \CutCorner{\ang}
      \ShowTriangleTurn{\ang}
      \foreach \v in \drops {\draw[project] (\v)--(\v |- S);}
      \draw[through] (10,-80)--(10,42);
      \draw[edge,trail] (A)--(B);
      \draw[edge,trail] (A)--(C);
      \draw[wire,trail] (A |- R)--(B |- R);
      \draw[edge,trail] (A |- S)--(C |- S);
      \ifnum\ang=0
        \draw[edge,trail] (B)--(C);
        \draw[wire,trail] (B |- R)--(C |- R);
        \rulertick{B |- R}
      \else
        \draw[edge,trail] (C)--(B);
        \ifnum\ang=-60 \draw[edge,trail] (C |- S)--(B |- S); \rulertick{C |- S}\fi
      \fi
      \foreach \v in {A,\finish}{\rulertick{\v |- R}\rulertick{\v |- S}}
      \markpt{A}{\pa}{A}\markpt{B}{\pb}{B}\markpt{C}{\pc}{C}
    \end{scope}
  }
\end{tikzpicture}}

\newcommand{\OneUnit}{\begin{tikzpicture}[primer]
  \foreach \i/\ang/\shadow in {0/0/1,1/60/{1/2},2/90/0}{
    \begin{scope}[shift={({144*\i},0)}]
      \coordinate (U) at ({180-\ang}:\unitHalf pt); \coordinate (V) at ({-\ang}:\unitHalf pt);
      \coordinate (R) at (0,-49);
      \draw[given] (0,0) circle[radius=\unitHalf pt] (-55,-49)--(55,-49);
      \ifnum\i=1 \draw[turn] (\unitHalf,0) arc[start angle=0,end angle=-54,radius=\unitHalf pt];\fi
      \ifnum\i=2 \draw[turn] (-60:\unitHalf pt) arc[start angle=-60,end angle=-83,radius=\unitHalf pt];\fi
      \ifnum\i<2
        \draw[project] (U)--(U |- R) (V)--(V |- R);
        \draw[wire] (U |- R)--(V |- R);
        \rulertick{U |- R}
      \else
        \draw[project] (V)--(V |- R);
      \fi
      \draw[edge] (U)--(V);\vertexdot{U}\vertexdot{V}
      \rulertick{V |- R}
      \node[base,yshift=-3pt] at (R) {\(\shadow\)};
    \end{scope}
  }
\end{tikzpicture}}

\newcommand{\DoubleSpan}{\begin{tikzpicture}[primer]
  \foreach \i/\t in {0/AB,1/BC,2/CA}{
    \begin{scope}[shift={({82*\i},0)}]
      \draw[edge] (0,0)--(82,0);
      \node[above] at (41,3) {\(\t\)};
      \node[below] at (41,-1) {\(s\)};
    \end{scope}
  }
  \draw[project] (0,-3)--(0,-38) (246,-3)--(246,-38) (123,-15)--(123,-33);
  \foreach \x in {82,164}\draw[project] (\x,-5)--(\x,-33);
  \foreach \x in {0,82,164,246}\draw[edge] (\x,4)--(\x,-4);
  \draw[wire] (0,-35)--(246,-35);
  \foreach \x in {0,123,246}\draw[edge] (\x,-31)--(\x,-39);
  \foreach \x in {61.5,184.5}\node[base] at (\x,-40) {\(3s/2\)};
\end{tikzpicture}}

\newcommand{\OtherShadows}{\begin{tikzpicture}[primer]
 \foreach \i in {0,1}{
  \begin{scope}[shift={({144*\i},0)}]
    \foreach \j in {0,...,4}\coordinate (p\j) at ({99+72*\j}:41pt);
    \coordinate (R) at (0,-54);
    \draw[given] (-56,-54)--(56,-54);
    \ifnum\i=0 \draw[wire] (p1 |- R)--(p4 |- R);\else \draw[edge] (p1 |- R)--(p4 |- R);\fi
    \ifnum\i=0
      \def\pathlist{1,0,4}
      \draw[given] (p1)--(p2)--(p3)--(p4);
    \else
      \def\pathlist{1,2,3,4}
      \draw[given] (p1)--(p0)--(p4);
    \fi
    \foreach \j in \pathlist{\draw[project] (p\j)--(p\j |- R);\rulertick{p\j |- R}}
    \ifnum\i=0
      \draw[edge,trail] (p1)--(p0);\draw[edge,trail] (p0)--(p4);
      \node[base] at (0,-58) {Clockwise};
    \else
      \draw[edge,trail] (p1)--(p2);\draw[edge,trail] (p2)--(p3);\draw[edge,trail] (p3)--(p4);
      \node[base] at (0,-58) {Counterclockwise};
    \fi
    \foreach \j in {0,...,4}{\vertexdot{p\j}}
  \end{scope}
 }
 \begin{scope}[shift={(288,0)}]
    \coordinate (p0) at (1.814,11.178);
    \coordinate (p1) at (27.915,-25.735);
    \coordinate (p2) at (13.076,41.037);
    \coordinate (p3) at (39.176,4.124);
    \coordinate (p4) at (-39.176,-4.124);
    \coordinate (p5) at (-13.076,-41.037);
    \coordinate (p6) at (-27.915,25.735);
    \coordinate (p7) at (-1.814,-11.178);
    \coordinate (R) at (0,-54);
    \draw[given] (-56,-54)--(56,-54);
    \draw[wire] (p4 |- R)--(p3 |- R);
    \foreach \j in {4,5,1,3}\draw[project] (p\j)--(p\j |- R);
    \draw[project] (p5)--(p7)--(p3) (p6)--(p7);
    \draw[edge] (p4)--(p6)--(p2)--(p3) (p4)--(p0)--(p1) (p0)--(p2);
    \draw[edge,trail] (p4)--(p5);\draw[edge,trail] (p5)--(p1);\draw[edge,trail] (p1)--(p3);
    \foreach \j in {0,...,7}{\vertexdot{p\j}}
    \foreach \j in {4,5,1,3}{\rulertick{p\j |- R}}
    \node[base] at (0,-58) {Three edge directions};
 \end{scope}
\end{tikzpicture}}
 \newcommand{\rankgrid}[4]{\begin{scope}[shift={(#1,0)}]
   \pgfmathsetmacro{\leftedge}{-11*#2}
   \foreach \item [count=\j from 0] in {#3}{
     \begin{scope}[shift={({\leftedge+22*\j},0)}]
       \node at (11,31) {\(\item\)};
       \ifnum\item=0
        \fill[wash] (0,0) rectangle (22,22);
        \node at (11,11) {\(1\)};\node[guide] at (11,-11) {\(0\)};
       \else
        \ifnum\item=11
          \fill[wash] (0,-22) rectangle (22,0);
          \node at (11,-11) {\(1\)};\node[guide] at (11,11) {\(0\)};
        \else
          \node[guide] at (11,11) {\(0\)};\node[guide] at (11,-11) {\(0\)};
          \ifnum#4<2 \ifnum\item=1 \entryring{11,11}\fi\fi
        \fi
       \fi
       \ifnum#4=3
         \ifnum\item=0 \fill[wash] (0,-44) rectangle (22,-22);\node at (11,-33) {\(1\)};
         \else\ifnum\item=11 \fill[wash] (0,-44) rectangle (22,-22);\node at (11,-33) {\(1\)};
         \else\node[guide] at (11,-33) {\(0\)};\fi\fi
       \fi
     \end{scope}
   }
   \ifnum#4=3
     \def\low{-44}\node at ({\leftedge-9},-33) {\(\ast\)};
     \draw[given] (\leftedge,-22)--(-\leftedge,-22);
   \else\def\low{-22}\fi
   \pgfmathtruncatemacro{\lastcol}{#2-1}
   \foreach \j in {1,...,\lastcol}
    \draw[given] ({\leftedge+22*\j},\low)--({\leftedge+22*\j},22);
   \draw[given] (\leftedge,0)--(-\leftedge,0);
   \draw[edge] (\leftedge,\low) rectangle (-\leftedge,22);
   \node at ({\leftedge-9},11) {\(0\)}; \node at ({\leftedge-9},-11) {\(1\)};
   \node at ({\leftedge-22},0) {\(A\)};
   \node at (0,44) {\(BC\)};
 \end{scope}}
\newcommand{\CutAtA}{\begin{tikzpicture}[primer]
  \PanelSpan
  \begin{scope}[shift={(0,-22)}]
    \points{65}
    \cornercut{A}{B}{C}
    \draw[project] (A)--(B)--(C)--cycle;
    \readings{i}{i}{i}\cutstroke
  \end{scope}
  \rankgrid{144}{2}{00,10}{1}
  \rankgrid{288}{2}{01,11}{1}
  \node[base] at (144,-25) {\(C=0\)};
  \node[base] at (288,-25) {\(C=1\)};
\end{tikzpicture}}
\newcommand{\Reorder}{\begin{tikzpicture}[primer]
  \PanelSpan
  \rankgrid{0}{4}{00,10,01,11}{1}
  \rankgrid{144}{4}{00,01,10,11}{1}
  \rankgrid{288}{2}{00,11}{1}
  \draw[edge,{Stealth[length=4.5pt,width=3.5pt]}-{Stealth[length=4.5pt,width=3.5pt]}] (133,-25) to[out=-60,in=-120] (155,-25);
  \node[base] at (0,-31) {Side by side};
  \node[base] at (144,-31) {Swap the middle two};
  \node[base] at (288,-31) {Keep \(00\) and \(11\)};
\end{tikzpicture}}
\newcommand{\KeepRelation}{\begin{tikzpicture}[primer]
  \PanelSpan
  \rankgrid{0}{4}{00,01,10,11}{2}
  \rankgrid{144}{4}{00,01,10,11}{3}
  \begin{scope}[shift={(288,0)}]
    \node at (0,44) {\(C\)};
    \node at (-44,0) {\(A\)};
    \foreach \j in {0,1}{
     \node at ({22*\j-11},31) {\(\j\)};
     \node at (-31,{11-22*\j}) {\(\j\)};
    }
    \node at (-31,-33) {\(\ast\)};
    \fill[wash] (-22,0) rectangle (0,22) (0,0) rectangle (22,-22) (-22,-44) rectangle (22,-22);
    \draw[given] (0,-44)--(0,22) (-22,0)--(22,0) (-22,-22)--(22,-22);
    \draw[edge] (-22,-44) rectangle (22,22);
    \node at (-11,11) {\(1\)};\node at (11,-11) {\(1\)};
    \node[guide] at (11,11) {\(0\)};\node[guide] at (-11,-11) {\(0\)};
    \node at (-11,-33) {\(1\)};\node at (11,-33) {\(1\)};
  \end{scope}
  \node[base] at (0,-49) {Two rows};
  \node[base] at (144,-49) {Append their sum};
  \node[base] at (288,-49) {Forget \(B\)};
\end{tikzpicture}}
\newcommand{\FourBySixteen}{\begin{tikzpicture}[primer]
  \node at (-30,0) {\(A\)};
  \node at (-14,43) {\(C\)};
  \node at (-14,61) {\(B\)};
  \node at (286,0) {\(A\)};
  \node at (350,61) {\(B=C\)};
  \foreach \a/\tag in {0/00,1/01,2/10,3/11}{
    \node at (-14,{25.5-17*\a}) {\(\tag\)};
    \node at (302,{25.5-17*\a}) {\(\tag\)};
    \node at ({324.5+17*\a},43) {\(\tag\)};
    \node at ({30+60*\a},61) {\(\tag\)};
    \draw[edge] ({60*\a+1},52)--({60*\a+59},52);
    \foreach \i/\t in {0/00,1/01,2/10,3/11}{
       \node[smalltag] at ({60*\a+15*\i+7.5},43) {\(\t\)};
    }
    \fill[wash] ({75*\a},{34-17*\a}) rectangle ++(15,-17);
    \fill[wash] ({316+17*\a},{34-17*\a}) rectangle ++(17,-17);
    \node at ({75*\a+7.5},{25.5-17*\a}) {\(1\)};
    \node at ({324.5+17*\a},{25.5-17*\a}) {\(1\)};
    \ifnum\a=1 \entryring{82.5,8.5}\entryring{341.5,8.5}\fi
  }
  \foreach \j in {1,...,15}\draw[given] ({15*\j},34)--({15*\j},-34);
  \foreach \j in {1,2,3}{
    \draw[given] (0,{34-17*\j})--(240,{34-17*\j})
         (316,{34-17*\j})--(384,{34-17*\j}) ({316+17*\j},34)--({316+17*\j},-34);
  }
  \draw[edge] (0,-34) rectangle (240,34) (316,-34) rectangle (384,34);
  \draw[turn] (251,0)--(274,0);
\end{tikzpicture}}

\newcommand{\EachEnd}{\begin{tikzpicture}[primer]
  \PanelSpan
  \foreach \x/\p/\ang in {0/C/0,144/A/-30,288/B/-60}{
    \begin{scope}[shift={(\x,0)}]
      \coordinate (A) at ({210+\ang}:\triRadius pt);
      \coordinate (B) at ({90+\ang}:\triRadius pt);
      \coordinate (C) at ({330+\ang}:\triRadius pt);
      \CutCorner{\ang}
      \ShowTriangleTurn{\ang}
      \ifnum\x=0
        \draw[given] (A)--(B);\draw[wire] (A)--(C)--(B);
        \markpt{A}{left}{A}\markpt{B}{above}{B}\markpt{C}{right}{C}
      \else\ifnum\x=144
        \draw[given] (B)--(C);\draw[wire] (B)--(A)--(C);
        \markpt{A}{left}{A}\markpt{B}{right}{B}\markpt{C}{right}{C}
      \else
        \draw[given] (A)--(C);\draw[wire] (A)--(B)--(C);
        \markpt{A}{left}{A}\markpt{B}{right}{B}\markpt{C}{left}{C}
      \fi\fi
      \draw[through] (10,-47)--(10,42);
      \node[base] at (0,-50) {At least \(n\) at \(\p\)};
    \end{scope}
  }
\end{tikzpicture}}
\newcommand{\DoubleCount}{\begin{tikzpicture}[primer]
  \foreach \i/\t in {0/C,1/A,2/B}{
   \begin{scope}[shift={({82*\i},0)}]
     \draw[edge] (0,0)--(82,0);
     \node[above] at (41,3) {\(\t\)};
     \node[below] at (41,-1) {\(n\)};
   \end{scope}
  }
  \draw[project] (0,-3)--(0,-38) (246,-3)--(246,-38) (123,-15)--(123,-33);
  \foreach \x in {0,82,164,246}\draw[edge] (\x,4)--(\x,-4);
  \draw[wire] (0,-35)--(246,-35);
  \foreach \x in {0,123,246}\draw[edge] (\x,-31)--(\x,-39);
  \foreach \x in {61.5,184.5}\node[base] at (\x,-40) {\(3n/2\)};
\end{tikzpicture}}
\newcommand{\BothEnds}{\makebox[\marginparwidth][c]{\begin{tikzpicture}[primer]
    \draw[wire] (0,0)--(60,0);
    \foreach \x in {12,48}{
      \draw[through] (\x,-11)--(\x,11);
    }
    \markpt{0,0}{smalltag,left}{A}\markpt{60,0}{smalltag,right}{B}
  \end{tikzpicture}}}
 \newcommand{\ErrorTable}[3]{\begin{scope}[shift={(#1,0)}]
   \fill[wash] (-33,0) rectangle (0,33) (0,0) rectangle (33,-33);
   \ifodd#2 \fill[wash] (-33,-33) rectangle (0,0);\fi
   \ifnum#2>1 \fill[wash] (0,0) rectangle (33,33);\fi
   \draw[given] (-33,0)--(33,0) (0,33)--(0,-33);
   \draw[edge] (-33,-33) rectangle (33,33);
   \node at (-16.5,16.5) {\(1\)};\node at (16.5,-16.5) {\(1\)};
   \ifodd#2 \node at (-16.5,-16.5) {\(8\)};\else\node[guide] at (-16.5,-16.5) {\(0\)};\fi
   \ifnum#2>1 \node at (16.5,16.5) {\(1/8\)};\else\node[guide] at (16.5,16.5) {\(0\)};\fi
   \ifnum#3>0
     \draw[turn] (-29,15)--(-29,-13);
     \node[left=1.5pt] at (-33,0) {\(\times 8\)};
     \ifnum#3=1 \entryring{-16.5,-16.5}\fi
     \ifnum#3=2
       \draw[turn] (29,15)--(29,-13);
       \node[right=1.5pt] at (33,0) {\(\times 8\)};
       \entryring[10.25pt]{16.5,16.5}
     \fi
   \fi
   \ifnum#3=-1 \entryring{-16.5,-16.5}\fi
   \ifnum#3=-2 \entryring{16.5,16.5}\fi
 \end{scope}}
\newcommand{\ChangeSquare}{\begin{tikzpicture}[primer]
 \PanelSpan
 \ErrorTable{0}{0}{0}
 \ErrorTable{144}{1}{1}
 \ErrorTable{288}{3}{2}
 \node[base] at (0,-38) {Both rows needed};
 \node[base] at (144,-38) {Change one entry};
 \node[base] at (288,-38) {One row suffices};
\end{tikzpicture}}
\newcommand{\Counter}{\begin{tikzpicture}[primer]
 \PanelSpan
 \foreach \i/\a/\b/\d in {0/0/0/0,1/1/1/7,2/1/0/8}{
  \begin{scope}[shift={({144*\i},0)}]
    \fill[wash] (-30,-12) rectangle (30,12);
    \draw[edge] (-30,-12) rectangle (30,12);
    \foreach \x in {-10,10}\draw[given] (\x,-12)--(\x,12);
    \foreach \x in {-20,0,20}\node at (\x,0) {\(\b\)};
    \ifnum\i=2 \node[guide] at (-40,0) {\(1\)};\fi
    \node[base] at (0,-16) {Count \(\d\)};
  \end{scope}
 }
 \draw[turn] (44,0)--(100,0);\node[above] at (72,0) {\(+7\)};
 \draw[turn] (187,0)--(235,0);\node[above] at (211,0) {\(+1\)};
\end{tikzpicture}}
\newcommand{\Bisect}{\begin{tikzpicture}[primer]
 \PanelSpan
 \foreach \i/\n in {0/2,1/4,2/8}{
  \begin{scope}[shift={({144*\i-50},0)}]
    \draw[given] (0,0)--(100,0);
    \foreach \j in {0,...,\n}\draw[edge] ({100*\j/\n},-3)--++(0,6);
    \draw[wire] (0,0)--({100/\n},0);
    \rulertick{{100/\n},0}
    \node[above=2pt] at ({100/\n},0) {\(1/\n\)};
    \node[base] at (0,-3) {\(0\)};\node[base] at (100,-3) {\(1\)};
  \end{scope}
 }
\end{tikzpicture}}
\newcommand{\BinaryPlaces}{\begin{tikzpicture}[primer]
 \foreach \v/\txt in {0/{Whole number},174/{Reciprocal}}{
    \node at ({\v+48},23) {\txt};
    \draw[given] ({\v-16},14)--({\v+112},14);
 }
 \foreach \row/\q/\val in {0/2/4,1/3/8,2/4/16}{
   \begin{scope}[shift={(0,{-23*\row})}]
     \node[left] at (-25,0) {\(\val\)};
     \node[right] at (298,0) {\(1/\val\)};
     \fill[wash] ({105-18*\q},-8) rectangle (105,8)
                (188,-8) rectangle ({188+18*\q},8);
     \node[guide] at ({96-18*\q},0) {\(1\)};
     \node at (177,0) {\(0\mathord{.}\)};
     \foreach \i in {1,...,\q}{
       \draw[given] ({105-18*\i},-8)--++(0,16);
       \draw[given] ({188+18*\i},-8)--++(0,16);
       \node at ({114-18*\i},0) {\(0\)};
       \ifnum\i=\q \node at ({179+18*\i},0) {\(1\)};
       \else \node at ({179+18*\i},0) {\(0\)};\fi
     }
     \draw[edge] ({105-18*\q},-8) rectangle (105,8)
              (188,-8) rectangle ({188+18*\q},8);
   \end{scope}
 }
\end{tikzpicture}}
\newcommand{\CorrectionSquare}[6]{\begin{scope}[shift={(#1,0)}]
    \node[above=2pt] at (0,30) {#2};
    \foreach \x/\y/\value in {-15/15/{#3},15/15/{#4},-15/-15/{#5},15/-15/{#6}}{
      \def\blankentry{0}
      \ifx\value\blankentry
        \node[guide] at (\x,\y) {\(0\)};
      \else
        \fill[wash] (\x-15,\y-15) rectangle ++(30,30);
        \node at (\x,\y) {\(\value\)};
      \fi}
    \draw[given] (-30,0)--(30,0) (0,-30)--(0,30);
    \draw[edge] (-30,-30) rectangle (30,30);
  \end{scope}}
\newcommand{\Restore}{\begin{tikzpicture}[primer]
  \PanelSpan
  \CorrectionSquare{0}{\(Z\)}{1}{1/8}{8}{1}
  \CorrectionSquare{96}{\(G\)}{0}{0}{-8}{0}
  \CorrectionSquare{192}{\(L\)}{0}{-1/8}{0}{0}
  \CorrectionSquare{288}{First square}{1}{0}{0}{1}
  \foreach \x/\op in {48/+,144/+,240/=}\node at (\x,0) {\large \(\op\)};
  \filldraw[edge,fill=wash] (75,-51) rectangle (117,-37);
  \draw[given] (89,-51)--(89,-37) (103,-51)--(103,-37);
  \foreach \x in {82,96,110}\node at (\x,-44) {\(0\)};
  \draw[given] (160,-44)--(224,-44);
  \foreach \j in {0,...,8} \rulertick{160+8*\j,-44}
  \draw[wire] (160,-44)--(168,-44);
  \included{168,-44}
\end{tikzpicture}}
\newcommand{\Precision}{\begin{tikzpicture}[primer]
  \foreach \y/\n/\txt in {0/4/{Two places},-27/8/{Three places}}{
    \node[left=7pt] at (0,\y) {\txt};
    \draw[edge] (0,\y)--(248,\y);
    \foreach \i in {0,...,\n}\draw[edge] ({248*\i/\n},\y-4)--++(0,8);
  }
  \draw[project] (31,6)--(31,-29);
  \node[above] at (31,6) {\(1/8\)};
  \excluded{31,0}
  \included{31,-27}
  \foreach \x/\n in {0/0,62/{1/4},124/{1/2},186/{3/4},248/1}
     \node[base] at (\x,-32) {\(\n\)};
\end{tikzpicture}}
\newcommand{\FewerPlaces}{\begin{tikzpicture}[primer]
 \node at (114,17) {Counter places \(q\)};
 \node at (285,17) {Places after the point \(b\)};
 \node at (377,17) {Ratio \(b/q\)};
 \foreach \a/\z in {0/228,237/333,352/402} \draw[given] (\a,9)--(\z,9);
 \foreach \row/\q/\b/\den in {0/4/1/4,1/16/2/8,2/64/4/16}{
  \begin{scope}[shift={(0,{-19*\row})}]
    \node at (7,0) {\(\q\)};
    \draw[edge] (22,-5) rectangle ({22+3.2*\q},5);
    \pgfmathtruncatemacro{\lastplace}{\q-1}
    \foreach \j in {1,...,\lastplace} \draw[given] ({22+3.2*\j},-5)--++(0,10);
    \filldraw[edge,fill=black!20] (285,-5) rectangle ({285+3.2*\b},5);
    \ifnum\b>1
      \pgfmathtruncatemacro{\lastplace}{\b-1}
      \foreach \j in {1,...,\lastplace} \draw[edge] ({285+3.2*\j},-5)--++(0,10);
    \fi
    \node at (271,0) {\(\b\)};
    \node at (377,0) {\(\b/\q\ifnum\row>0 =1/\den\fi\)};
  \end{scope}
 }
\end{tikzpicture}}
\newcommand{\NormSteps}{\begin{tikzpicture}[primer]
  \PanelSpan
  \foreach \i in {0,1,2}{
   \begin{scope}[shift={({144*\i-30},0)}]
    \ifnum\i<2
      \draw[edge] (0,0)--(60,0)--(60,32);
      \draw[given] (55,0)--(55,5)--(60,5);
      \node[below] at (30,0) {First};
      \node[right] at (60,16) {Second};
      \ifnum\i=1\draw[wire] (0,0)--(60,32);\fi
    \else
      \draw[given] (0,0)--(60,0)--(60,32);
      \draw[edge] (0,0)--(60,32)--(44,62);
      \draw[given] (55.59,29.65)--(53.24,34.06)--(57.65,36.41);
      \node[right=4pt] at (52,47) {Third};
      \draw[wire] (0,0)--(44,62);
    \fi
   \end{scope}
  }
\end{tikzpicture}}
 \newcommand{\TwoWiresMargin}{\makebox[\marginparwidth][c]{\begin{tikzpicture}[primer,baseline=32pt,every node/.append style={smalltag}]
  \foreach \i/\t in {0/U,1/V}{
    \begin{scope}[shift={(7,{-60*\i})}]
      \points{36}
      \ifnum\i=0
        \draw[project] (B)--(C)--(A);\draw[wire] (A)--(B);
      \else
        \draw[project] (A)--(B) (C)--(A);\draw[wire] (B)--(C);
      \fi
      \markpt{A}{below left=1pt}{A}
      \markpt{B}{above=2pt}{B}
      \markpt{C}{below right=1pt}{C}
      \node at (-39,12) {\(\t\)};
    \end{scope}
  }
\end{tikzpicture}}}
\newcommand{\RankCuts}{\makebox[\marginparwidth][c]{\begin{tikzpicture}[primer,every node/.append style={smalltag}]
 \foreach \x/\point in {0/A,24/B,48/C}{
   \node at (\x,12) {\(\point\)};
 }
 \draw[given] (-8,6)--(56,6);
 \foreach \y/\name/\ra/\rb/\rc in {0/{U}/2/2/1,-12/{V}/1/2/2,-24/{U+V}/2/2/2}{
   \node[left=10pt] at (0,\y) {\(\name\)};
   \node at (0,\y) {\(\ra\)};
   \node at (24,\y) {\(\rb\)};
   \node at (48,\y) {\(\rc\)};
 }
\end{tikzpicture}}}
\newcommand{\TwoInputs}{\begin{tikzpicture}[primer]
  \PanelSpan
  \foreach \i/\t in {0/U,1/V,2/{U+V}}{
    \begin{scope}[shift={({144*\i-37.8},0)}]
      \CubePoints{54}\CubeEdges{edge}
      \foreach \j in {001,010,100,101,111}{\CubeScore{t\j}{0}}
      \ifnum\i=1 \CubeScore{t110}{0}\else\CubeScore{t110}{1}\fi
      \ifnum\i=0 \CubeScore{t011}{0}\else\CubeScore{t011}{1}\fi
      \ifnum\i=2 \CubeScore{t000}{2}\else\CubeScore{t000}{1}\fi
      \entryring{t000}
      \node[base] at (37.8,-12) {\(\t\)};
    \end{scope}
  }
  \node at (72,35) {\large \(+\)};
  \node at (216,35) {\large \(=\)};
\end{tikzpicture}}

\newcommand{\LabelBlocks}{\begin{tikzpicture}[primer]
  \PanelSpan
  \begin{scope}[shift={(-44.8,2.7)}]
    \IndexCube{64}
    \node[left=8pt] at (t000) {\(000\)};
    \node[right=8pt] at (t111) {\(111\)};
  \end{scope}
  \draw[turn] (56,44.3)--(103,44.3);
  \BackBlocks{119.6}{U}
  \FrontBlocks{240.6}{V}
  \node[base] at (0,-8) {One shared bit};
  \node[base] at (167,-8) {Back half, label \(0\)};
  \node[base] at (288,-8) {Front half, label \(1\)};
\end{tikzpicture}}

\newcommand{\miniSquare}[2]{\begin{scope}[shift={(#1,0)}]
    \ifnum#2=1 \else\fill[wash] (-21,0) rectangle (0,21);\fi
    \ifnum#2=0 \else\fill[wash] (0,-21) rectangle (21,0);\fi
    \draw[given] (0,-21)--(0,21) (-21,0)--(21,0);
    \draw[edge] (-21,-21) rectangle (21,21);
    \ifnum#2=1 \node[guide] at (-10.5,10.5) {\(0\)};\else\node at (-10.5,10.5) {\(u\)};\fi
    \ifnum#2=0 \node[guide] at (10.5,-10.5) {\(0\)};\else\node at (10.5,-10.5) {\(v\)};\fi
    \node[guide] at (-10.5,-10.5) {\(0\)};\node[guide] at (10.5,10.5) {\(0\)};
  \end{scope}}
\newcommand{\RemoveLabels}{\begin{tikzpicture}[primer]
  \miniSquare{0}{0}\miniSquare{60}{1}
  \node at (30,0) {\(+\)};
  \node[above] at (0,22) {Label \(0\)};
  \node[above] at (60,22) {Label \(1\)};
  \draw[turn] (90,0)--(119,0);
  \miniSquare{150}{2}
  \draw[turn] (181,0)--(210,0);
  \filldraw[edge,fill=wash] (220.5,-21) rectangle (241.5,21);
  \draw[given] (220.5,0)--(241.5,0);
  \node at (231,10.5) {\(u\)};\node at (231,-10.5) {\(v\)};
  \draw[turn] (252,0)--(282,0);
  \filldraw[edge,fill=wash] (294,-10.5) rectangle (337,10.5);
  \node at (315.5,0) {\(u+v\)};
  \node[base] at (30,-26) {Two squares};
  \node[base] at (150,-26) {Add at \(C\)};
  \node[base] at (231,-26) {Add at \(B\)};
  \node[base] at (315.5,-26) {Add at \(A\)};
\end{tikzpicture}}

\newcommand{\Calibration}{\begin{tikzpicture}[primer]
  \PanelSpan
  \node[left=4pt] at (-25,-24) {Price};\draw[edge] (-25,-24)--(313,-24);
  \foreach \i/\price in {0/1,1/{3/2},2/2}{
   \begin{scope}[shift={({144*\i},0)}]
    \points{60}
    \ifnum\i=0
       \draw[wire] (A)--(B);\draw[project] (B)--(C)--(A);
       \readings{i}{i}{0}\node at (-15.8,16) {\(i\)};\node at (-6.25,32.5) {\(i\)};
    \else
       \ifnum\i=1
         \draw[project] (A)--(B)--(C)--cycle;
         \readings{i}{i}{i}
       \else
         \draw[wire] (A)--(B)--(C);\draw[project] (C)--(A);
         \readings{i}{(i,j)}{j}\node at (-15.8,16) {\(i\)};\node at (-6.25,32.5) {\(i\)};\node at (15.8,16) {\(j\)};\node at (6.25,32.5) {\(j\)};
       \fi
    \fi
    \draw[wire] (0,-29)--(0,-19);
    \node[base] at (0,-30) {\(\price\)};
   \end{scope}
  }
  \draw[turn] (246,25)--(186,25);
  \node[above=2pt] at (216,25) {Keep \(i=j\) at \(B\)};
  \draw[turn] (102,25)--(42,25);
  \node[above=2pt] at (72,25) {Add at \(C\)};
\end{tikzpicture}}
\newcommand{\BitChoices}[3]{\begin{scope}[shift={(#1,#2)}]
    \foreach \j in {0,1}{
      \ifnum#3=2
        \node at ({32*\j-16},0) {\(\j\)};
      \else
        \node[fill=wash,inner sep=2pt] at ({32*\j-20},0) {\(#3\)};
        \node at ({32*\j-12},0) {\(\j\)};
      \fi
    }
    \draw[given] (0,-12)--(0,12);
    \draw[edge] (-32,-12) rectangle (32,12);
  \end{scope}}
\newcommand{\TwinBlocks}{\begin{tikzpicture}[primer]
  \PanelSpan
  \BackBlocks{-47.4}{T}
  \FrontBlocks{73.6}{T}
  \draw[turn] (184,44.3)--(231,44.3);
  \Assembled{243.2}{T}{T}
  \node[base] at (0,-8) {Back half, label \(0\)};
  \node[base] at (121,-8) {Front half, label \(1\)};
  \node[base] at (288,-8) {Together, \(T\oplus T\)};
\end{tikzpicture}}
\newcommand{\SharedSizes}{\begin{tikzpicture}[primer]
  \PanelSpan
  \BitChoices{0}{0}{2}
  \foreach \y/\digit in {18/0,-18/1}{
    \BitChoices{141}{\y}{\digit}
    \draw[turn] (41,0)--(53,0)--(74,\y)--(96,\y);
    \BitChoices{288}{\y}{2}
    \draw[turn] (187,\y)--(242,\y);
  }
  \node[base] at (0,-34) {One shared bit};
  \node[base] at (141,-34) {Put the label first};
  \node[base] at (288,-34) {Cover the label};
\end{tikzpicture}}
\newcommand{\DoubleSize}{\begin{tikzpicture}[primer]
  \PanelSpan
  \node[above] at (83,14) {Size};
  \node[above] at (307,14) {Price};
  \node[left=9pt] at (22,0) {\(U\)};
  \node[left=9pt] at (22,-36) {\(U\oplus U\)};
  \SizeBar{22}{0}{122}{U}
  \SizeBar{22}{-36}{122}{U}
  \SizeBar{144}{-36}{122}{U}
  \node at (307,0) {\(P\)};
  \node at (307,-36) {\(P+3/2\)};
  \draw[project] (144,-11)--(144,-25);
\end{tikzpicture}}
\newcommand{\SizeBar}[4]{\begin{scope}[shift={(#1,#2)}]
   \filldraw[edge,fill=wash] (0,-11) rectangle (#3,11);
   \node at ({#3/2},0) {\(#4\)};
 \end{scope}}
\newcommand{\CompareLengths}{\begin{tikzpicture}[primer]
 \PanelSpan
 \node[left=9pt] at (22,0) {\(U\oplus U\)};
 \node[left=9pt] at (22,-36) {\(U\oplus V\)};
 \SizeBar{22}{0}{122}{U}
 \SizeBar{144}{0}{122}{U}
 \SizeBar{22}{-36}{122}{U}
 \SizeBar{144}{-36}{75}{V}
 \draw[project] (144,-11)--(144,-25) (266,-11)--(266,-47);
 \draw[edge] (219,-37)--(219,-42)--(266,-42)--(266,-37);
 \node[above] at (242.5,-41) {Gap};
 \node at (307,0) {\(P+3/2\)};
 \node at (307,-36) {\(\le P+3/2\)};
\end{tikzpicture}}
\newcommand{\ForgetPrice}{\begin{tikzpicture}[primer]
 \PanelSpan
 \node at (44,0) {\large \(U\oplus V\)};
 \node at (244,0) {\large \(U+V\)};
 \foreach \x in {44,244}{\node[base] at (\x,-14) {At most \(P+3/2\)};}
 \draw[turn] (72,0)--(216,0);
 \node[above=2pt] at (144,0) {Forget the label at \(C,B,A\)};
\end{tikzpicture}}
\newcommand{\LabelAllowance}{\begin{tikzpicture}[primer]
 \PanelSpan
 \foreach \j/\label in {0/00,1/01,2/10,3/11}{
   \node at ({12+88*\j},24) {\(\label\)};
 }
 \draw[project] (-32,-11) rectangle (320,11);
 \draw[project] (144,-11)--(144,11) (232,-11)--(232,11);
 \SizeBar{-32}{0}{88}{U}
 \SizeBar{56}{0}{54.098}{V}
 \SizeBar{144}{0}{69}{W}
 \node[guide] at (276,0) {Empty};
 \draw[edge] (-32,-17)--(-32,-22)--(144,-22)--(144,-17);
 \node[base] at (56,-24) {Two slots};
 \draw[edge] (-32,-46)--(-32,-51)--(320,-51)--(320,-46);
 \node[base] at (144,-53) {Four slots};
\end{tikzpicture}}
\newcommand{\DivideAllowance}{\begin{tikzpicture}[primer]
  \PanelSpan
  \foreach \i/\n/\f in {0/2/{3/4},1/4/{3/8},2/8/{3/16}}{
    \begin{scope}[shift={({144*\i-51},0)}]
      \draw[edge] (0,12)--(0,17)--(102,17)--(102,12);
      \node[above] at (51,17) {\(3/2\)};
      \draw[given] (0,0)--(102,0);
      \draw[wire] (0,0)--({102/\n},0);
      \foreach \j in {0,...,\n} \draw[edge] ({102*\j/\n},-4)--++(0,8);
      \node[base] at ({51/\n},-6) {\(\f\)};
      \node[base] at (51,-24) {\(\n\) bits};
    \end{scope}
  }
\end{tikzpicture}}
\newcommand{\PriceGuides}[3]{\path (-70,0)--(350,0);
  \foreach \x/\t in {52/{#1},132/{#2},212/{3/2}}{
    \draw[project] (\x,12)--(\x,#3);
    \node[above=2pt] at (\x,12) {\(\t\)};
  }}
\newcommand{\LeftPrices}[3]{\begin{scope}[shift={(0,#1)}]
    \node[left=7pt] at (0,0) {#3};
    \draw[given] (0,0)--(316,0);
    \fill[wash] (52,0) rectangle (#2,8);
    \draw[edge] (52,3)--(52,8)--(#2,8)--(#2,3);
    \draw[travel] (#2,0)--(0,0);
    \rulertick{52,0}
    \included{#2,0}
  \end{scope}}
\newcommand{\RightPrices}[1]{\begin{scope}[shift={(0,#1)}]
    \node[left=7pt] at (0,0) {Errors};
    \draw[given] (0,0)--(316,0);
    \draw[travel] (132,0)--(316,0);
    \excluded{132,0}
  \end{scope}}
\newcommand{\ThreeCaps}{\begin{tikzpicture}[primer]
  \PriceGuides{1}{5/4}{-88}
  \foreach \n/\y/\k/\f in {2/0/292/{3/4},4/-39/172/{3/8},8/-78/112/{3/16}}{
    \LeftPrices{\y}{\k}{\(\n\) shared bits}
    \node[below=2pt] at ({(52+\k)/2},\y) {\(+\f\)};
  }
\end{tikzpicture}}
\newcommand{\LabelPieces}{\begin{tikzpicture}[primer]
  \PriceGuides{1}{5/4}{-88}
  \foreach \n/\y/\k/\f in {1/0/112/{3/16},2/-39/172/{6/16},3/-78/232/{9/16}}{
    \LeftPrices{\y}{\k}{\(\n\) label \ifnum\n=1 bit\else bits\fi}
    \ifnum\n>1\draw[edge] (112,\y+3)--++(0,5);\fi
    \ifnum\n>2\draw[edge] (172,\y+3)--++(0,5);\fi
    \node[below=2pt] at ({(52+\k)/2},\y) {\(+\f\)};
  }
\end{tikzpicture}}
\newcommand{\PriceStop}{\begin{tikzpicture}[primer]
  \path (-70,0)--(350,0);
  \draw[given] (0,0)--(316,0);
  \foreach \x in {11,52,68,105,144,164,175,181,185,188}
    \fill[ink] (\x,0) circle[radius=1.65pt];
  \node[above=3pt] at (91,0) {Prices per bit};
  \draw[wire] (190,-5)--(190,9);
  \node[above] at (190,9) {\(p\)};
  \draw[project] (280,-5)--(280,9);
  \node[above=2pt] at (280,9) {Wire bound};
  \draw[turn] (277,6)--(196,6);
\end{tikzpicture}}
\newcommand{\WireAllowance}{\begin{tikzpicture}[primer]
  \PriceGuides{c}{\text{Halfway}}{-49}
  \LeftPrices{0}{172}{Larger \(\ell/n\)}
  \LeftPrices{-39}{112}{Smaller \(\ell/n\)}
\end{tikzpicture}}
\newcommand{\ErrorOnly}{\begin{tikzpicture}[primer]
  \PriceGuides{c}{\text{Halfway}}{-11}
  \RightPrices{0}
\end{tikzpicture}}
\newcommand{\MeetBounds}{\begin{tikzpicture}[primer]
  \PriceGuides{c}{\text{Halfway}}{-49}
  \fill[black!8] (112,7) rectangle (132,-46);
  \draw[project] (112,-2)--(112,-46);
  \draw[project] (132,7)--(132,-46);
  \LeftPrices{0}{112}{Wires}
  \RightPrices{-39}
\end{tikzpicture}}
 
\begin{document}
\pagenumbering{arabic}
\pdfbookmark[0]{One bit at three points}{onebit}
\thispagestyle{lesson}
\noindent{\fontsize{18.5}{22}\selectfont\primertitle\par}
\addvspace{15pt}
\setlength{\plateskip}{15pt}
\firstnote{\QuestionTriangle}
To share one \emph{bit}, the three corners of the triangle on the right must all read \(0\) or all read \(1\).

Let us start with one of the sides. Two points, \(A\) and \(B\), can be connected to form a line. Write either \(0\) or \(1\) at each end.

\plate{\TwoPoints}
\setlength{\plateskip}{8pt}

\firstnote{The marks give the address, or index, of a box. The number inside it is the score, or entry.\par\smallskip
\credit{ATG}{OpenAI (\emph{Arithmetic tensor geometry}, \S1.1)} compares sharing one bit on a segment and on a triangle.}
Use \(A\) to choose the row and \(B\) the column. Where they meet, write \(1\) if the marks agree and \(0\) if they differ. Begin with two zeros. They agree, so box \(00\) scores \(1\).

\plate{\EnterScores}

\firstnote{On the line, shading marks the digit that changed. In the square it marks the boxes that score \(1\). The ring follows our choice.}
Change \(B\) to move to the next column, \(A\) to move to the next row, then \(B\) to return to the first column. Follow the ring clockwise round the square.

\plate{\ChangeEnds}

\firstnote{The line shows which two points share the bit. The square gives their scores.\par\smallskip
In his \href{https://haoyangma.com/posts/openai-arithmetic-tensor-geometry/}{Chinese account of shared indices}, Haoyang Ma also goes from this square to \(000\) and \(111\).}
Change the mark at \(A\) to return to \(00\). The diagonal gives the two ways to agree, \(00\) and \(11\).

Now ask \(C\) to agree with \(A\) and \(B\). Make a copy of the square for each possible mark at \(C\). What happens to the \(1\) at \(00\)?

\plate{\ChooseSquares}

\firstnote{At each point \(0\) and \(1\) label two basis vectors. Choosing one at each point gives \(2\times2\times2\) possible addresses.}
It survives only when \(C\) reads \(0\). Read the marks in order \(A,B,C\). The rings pick out \(000\) and \(001\). Only \(000\) and \(111\) score \(1\).

The two squares give an array of eight scores, the coordinates of the \emph{tensor} for one bit shared by all three points. We need the whole pattern, both ones and all six zeros.

\newpage
\setlength{\plateskip}{7pt}
\pdfbookmark[1]{The eight entries and the three wires}{cube}
\firstnote{Read \(A\) down the rows, \(B\) across the columns and \(C\) from back to front. The two squares are the back and front layers. Follow the zero at \(001\).\par\medskip\AxisKey\par\medskip
For the two wires joined at \(B\), see \credit{Book}{\emph{Arithmetic Tensor Geometry Done Right}, ch.~0, p.~7}.}
Move each score to its corner. Put \(C=1\) in front of \(C=0\) and join matching corners. The ones at \(000\) and \(111\) now lie at opposite corners of a cube.

\plate{\FoldCube}

\noindent Read \(001\) clockwise from \(A\). Change \(C\) to get \(000\), then all three to get \(111\).

\plate{\CommonBits}

Our first square gave \(1\) for a match and \(0\) otherwise. We call this rule a \emph{wire}. How many wires will give us the eight scores in the cube?

\firstnote{Each wire joins two corners along a side. The heavy sides show which points share a bit.\par\smallskip\LabelsAtB}
Let \(A\) and \(B\) share a bit \(i\), and \(B\) and \(C\) an independent bit \(j\). Compare the bits at \(B\).

\plate{\JoinAtB}

\firstnote{Each box above labels one of the four columns of the \(2\times4\times2\) array. Before we drop \(01\), \(A=0,B=01,C=1\) scores \(1\times1=1\). To make column \(0\), multiply column \(00\) by \(1\) and the other three by \(0\), then add. For column \(1\) use \(11\) instead. At \(A\) a local linear map acts on rows, at \(C\) on layers. In the next drawing keep both marks. At \(B\) read \(AB\) before \(BC\).}
The four pairs at \(B\) label four columns. Drop \(01,10\) and relabel \(00,11\) as \(0,1\). Only \(000\) and \(111\) score \(1\), so two wires suffice. A \emph{local linear map} at \(B\) can multiply columns by numbers and add them by the same rule in every row and layer.

Now give each side an independent bit. Read clockwise, the previous side's bit first.

\plate{\AddWire}

\firstnote{Four pairs per point give \(4^3\) entries. Just \(2^3\) score \(1\), one per choice of the three bits.}
We read \(00,01,10\) at \(A,B,C\). Why does this score \(1\) with \(01\) at \(B\)? Follow each wire. The marks at its ends agree. In the \emph{tensor product} we multiply the scores, \(1\times1\times1=1\). A wire costs its length, here one. What length can we assign to all three points together?
 \newpage
\setlength{\plateskip}{10pt}
\pdfbookmark[1]{Two paths across a shadow}{cast}
\firstnote{The ruler stays fixed as the triangle turns. Put a tick where each perpendicular meets it. We are looking for one length for all three points together.}
We can use the average width of the triangle. Put a ruler below it. Drop a perpendicular from \(A\), then one from each of the other points. The distance between the outermost ticks is the \emph{width} along the ruler.

\plate{\MakeShadow}

\noindent As the triangle turns clockwise, the two ticks on the right draw together. They meet when \(BC\) stands upright, then change places. Follow \(B\) through the turn.

\plate{\Turning}

\noindent Hold the first triangle still. Trace the path from \(A\) through \(B\) to \(C\). The tick on the ruler moves right along the stretch below \(AB\), its \emph{shadow}, then along that of \(BC\). Going the other way round the triangle, from \(A\) straight to \(C\), covers the same width in one step.

\plate{\TwoWays}

\firstnote{The top line under each triangle follows the clockwise path. The line below it follows the counterclockwise path.}
In the middle \(B\) and \(C\) share a tick, so the shadow of \(BC\) has length zero. On the right the shadow of \(BC\) reappears on the lower path, running from \(C\) to \(B\).

The dark dashed line stays fixed and crosses one side on each path. It cuts off the grey corner, first \(C\), then \(A\), then \(B\). Follow the arrows from the leftmost tick to the rightmost. On the ruler neither path turns back, so the three shadows add up to twice the width.

\newpage
\pdfbookmark[1]{Measuring in unit segments}{scale}
\firstnote{The turn is continuous. The average gives every direction equal weight. The average shadow of a unit segment is shorter than one, so dividing by it increases the reading.}
Which shadow should count as one? Take a segment of length one and turn it. Its shadow starts at one, falls to half at a turn of \(60^\circ\), then vanishes when the segment stands upright.

\plate{\OneUnit}

\noindent Use the average shadow of this segment as our unit of length \(s\). A half-turn suffices, since the lengths then repeat. Each side of the triangle has length one and passes through the same directions, starting at a different angle. Its shadow also averages \(s\).

\plate{\DoubleSpan}

\firstnote{In \credit{Euc}{\emph{Euclidean geometry}, Theorem~5.3}, OpenAI uses the mean width on this scale to price a shared bit.}
Together the three shadows average \(3s\). That is twice the average width, one width for each path. Look straight up from the midpoint of the lower line. How far along the upper line are we? One whole unit and half the next. This gives \(3/2\), the \emph{normalized mean width} of our triangle. From here on, mean width is always normalized.

\aside{The two paths give \href{https://www.e-rara.ch/download/pdf/5771524.pdf\#page=3}{Cauchy's perimeter formula} in our units. In ordinary units, the perimeter of a convex figure is \(\pi\) times its average width.}
The average shadow of a side is \(s\) times its length. In any convex polygon the two paths from the leftmost tick to the rightmost each cover the width once. So the mean width is half the perimeter. What is it for a cube with unit edges?

\plate{\OtherShadows}

\firstnote{Here the cube is a solid with unit edges. Average over all directions on the sphere.}
Start at the corner whose tick is farthest left. Its three edges project to the right or to a point. Follow the arrows to the opposite corner, one step in each of these directions. Every other corner uses only some of these steps, so none reaches farther right. The three shadows now give one width. Use the average shadow of a unit segment in space as our unit. Each of the three shadows averages one, so the mean width is three.

Back on the triangle, two wires suffice to share a bit. How can the mean width \(3/2\) tell us how many wires we need?
 \newpage
\pdfbookmark[1]{Reading the cube as a table}{cut}
\firstnote{The same bit \(i\) appears at all three points. The cut groups \(B,C\) for reading the table. Their maps still act separately.}
To count the wire ends we need at each point, start at \(A\). Draw a cut separating \(A\) from \(B\) and \(C\). For one shared bit, only \(000\) and \(111\) score \(1\). Draw a square for each value of \(C\). Keep \(A\) for the row and use the pair \(BC\) for the column. As \(B\) changes, the columns read \(00,10\) when \(C=0\) and \(01,11\) when \(C=1\). Find the ringed zero at \(001\).

\plate{\CutAtA}

\firstnote{The full table is a \emph{flattening} of the tensor (\credit{ATG}{OpenAI, \emph{Arithmetic tensor geometry}}). Its rank is the rank across the cut \(A\mid BC\).}
Slide the squares together to make one table, or \emph{matrix}. Swap the two middle columns to group the pairs by \(B\) instead of \(C\). Both contain only zeros, since \(B\) and \(C\) disagree. Set them aside and the square for one wire remains.

\plate{\Reorder}

\firstnote{Each row has a \(1\) in a column where the other has a \(0\). Neither row can be a multiple of the other.}
Could we make the second row by multiplying the first by a number? We can't, since every multiple of the first row ends in zero and the second row ends in one. So we need both rows. The \emph{rank} of a matrix is the smallest number of rows from which we can make every row by multiplying by numbers and adding. Here the rank is two, with or without the columns of zeros.

Put the two columns back. At \(A\) add a third row, the sum of the first two. Then let \(B\) forget its bit by adding columns with the same \(C\). Does either step raise the rank?

\plate{\KeepRelation}

\firstnote{The star marks the extra row. To forget \(B\), add columns \(00\) and \(10\) for \(C=0\), then \(01\) and \(11\) for \(C=1\).}
Neither step does. The third row is still the sum of the first two, so the rank stays at two. In general no local linear map can raise the rank of the table for this cut. At \(A\) every new row is made from the old ones. At \(B\) or \(C\) we do the same thing to every row. If a row was twice the first plus the second, it still is. So the rows that sufficed before still suffice.

\newpage
\pdfbookmark[1]{Counting the ends of the wires}{ends}
\firstnote{Follow the ringed \(1\) in row \(01\). We have left the zeros blank. Above each group of four columns is the string at \(B\). Below it are the four choices at \(C\).}
Keep the cut at \(A\) and try sharing two bits. Each point now has a choice of four \emph{strings} of length two, from \(00\) to \(11\). In the row for \(01\), for instance, only the column with \(01\) at both \(B\) and \(C\) contains a \(1\). Drop the columns of zeros again.

\plate{\FourBySixteen}

\noindent Each row has a \(1\) in a column of its own, so the rank is four. A single wire ending at \(A\) shares one bit, a \emph{wire bit}, and gives only two rows. Every extra shared bit doubles the number of strings, and for \(n\) bits the rank is \(2^n\). \aside{A wire from \(B\) to \(C\) gives no new rows when we cut at \(A\), since it has no end there.} Suppose \(r\) wire bits have an end at \(A\), each on its own wire to \(B\) or \(C\). Before the local linear maps act, we have only \(2^r\) rows, one for each string at \(A\). The maps cannot raise the rank, so \(2^r\) must be at least \(2^n\). We need \(r\ge n\).

\aside{The first cut misses \(AB\). The next counts its wire bits at \(A\) and the last at \(B\).\par\medskip\BothEnds}
Hold the dashed line still and turn the triangle clockwise. The line cuts off \(C\), then \(A\), then \(B\). The two sides it crosses are drawn in heavy lines.

\plate{\EachEnd}

\firstnote{\credit{Feng}{Feng (\S1.6)} counts the ends at each corner. See also the three cuts in \credit{Book}{\emph{Arithmetic Tensor Geometry Done Right}, p.~7}.}
Each corner needs at least \(n\) ends, so all three need at least \(3n\). Each wire bit supplies two ends, so we need at least \(3n/2\) wire bits.

\plate{\DoubleCount}

\noindent Why the mean width? Hold the triangle still and slide the cut across the ruler. Between ticks it crosses at least \(n\) wires, so their shadows cover the width at least \(n\) times. Over all turns, each shadow averages \(s\) and the width \(3s/2\), giving the same bound.

\firstnote{The limit \(3/2\) follows from \href{https://doi.org/10.1515/crll.1987.375-376.406}{Strassen (1987)}. \credit{Euc}{OpenAI (\emph{Euclidean geometry})} gives a construction for long strings.}
One shared bit takes exactly two wires. One falls short of \(3/2\), and the pair joined at \(B\) works. For long strings we can use as close to \(3/2\) wire bits per shared bit as we like, with equally many wire bits on each side of the triangle.

Could two kinds of error lower the rank of the square for one wire?
 \newpage
\pdfbookmark[1]{Making two rows depend on one another}{changes}
\firstnote{Cut at \(A\) and keep the two columns where \(B\) and \(C\) agree, \(00\) and \(11\). They give this same square. The ring follows the entry we change.\par\smallskip
We use \(8\) for the power of two in \credit{Book}{\emph{Arithmetic Tensor Geometry Done Right}, pp.~10--11}. \credit{ATG}{OpenAI (\emph{Arithmetic tensor geometry}, p.~19)} gives the construction for larger squares.}
Yes, from two to one. In the square for \(AB\), a box scores \(1\) if the bits agree and \(0\) if they differ. Change the lower left zero to \(8\). What must we put in the upper right box to make the second row eight times the first?

\plate{\ChangeSquare}

\noindent Put \(1/8\) there. Eight times \(1\) gives \(8\), and eight times \(1/8\) gives \(1\). One row now suffices.

We can even make this last square without a wire. Give \(A\) the numbers \(1,8\) and \(B\) the numbers \(1,1/8\). Multiply the row's number by the column's number in each box. But how could a change of eight count as a small error?

\aside{The counter shows the remainder on division by eight. Adding or subtracting eight leaves the reading unchanged.}
A counter can miss it altogether. Count in binary, keeping only the last three places. From left to right they count fours, twos and ones, so at seven the counter is full. Add one and the leading \(1\) of \(1000\) falls outside the window.

\plate{\Counter}

\noindent The counter reads zero again. Now find the \(1/8\) from the upper right box on the ruler. Halve the interval from zero to one three times.

\plate{\Bisect}

\firstnote{Start at the units place. Move the \(1\) left to double the number, right to halve it.\par\medskip
Keep the wire \(BC\). Multiply its score by the entry for \(AB\) in our last square. We get \(1\) at \(000\) and \(111\), \(8\) at \(100\), \(1/8\) at \(011\) and zeros elsewhere.}
Try counters of two, three and four places. Each time we add a place, the whole number doubles and its reciprocal halves. Watch the two \(1\)s move apart.

\plate{\BinaryPlaces}

\noindent In the middle row the counter loses the \(1\). On the right the three places after the binary point count halves, quarters and eighths. In binary, \(0.001\) means one eighth.

A counter with \(q\) places returns to zero at \(2^q\), while \(1/2^q\) needs \(q\) places after the point. With fewer places after the point, the reciprocal falls between ticks. On the triangle we can now share one bit with just the wire \(BC\) and two errors. For long strings could we save a fixed amount below \(3/2\) wire bits per shared bit?

\newpage
\pdfbookmark[1]{The two corrections}{corrections}
\firstnote{Subtract eight from zero and the counter still reads \(000\). The ruler measures the length of the other correction, \(1/8\).}
Start with the square \(Z\) we made without a wire. Add \(G\) to cancel the \(8\) below the diagonal and \(L\) to cancel the \(1/8\) above it. We get our first square back.

\plate{\Restore}

\noindent At three points the tensor \(Y_n\) for \(n\) shared bits scores \(1\) when the three strings agree and \(0\) otherwise. To approximate it by a new \(Z\), which corrections may we use in \(Z+G+L=Y_n\)?

\firstnote{Here \(Y_n\) is a \emph{unit tensor} with \(2^n\) ones on the diagonal. By Pythagoras the final length is the square root of the sum of the squares of all the entry lengths. This is the Frobenius norm.}
Each entry of \(G\) must be an integer multiple of \(2^q\) so the counter reads zero. To measure all of \(L\) with one length, draw the absolute values of two entries, as lengths, at right angles. Take the hypotenuse and the next length as legs. Repeat.

\plate{\NormSteps}

\noindent Write \(\norm L\) for this final length, the \emph{norm} of \(L\). The \(2^n\) ones give \(\norm{Y_n}=\sqrt{2^n}\). As \(n\) grows, the ratio \(\norm L/\norm{Y_n}\) must tend to zero. It must eventually stay below a hundredth, a thousandth, or any positive fraction we choose.

\aside{Keep the first column fixed. For rank one the bottom row must still be eight times the top. Rounding \(1/8\) to \(0\) or \(1/4\) therefore forces \(0\) or \(2\) below it. Adding a multiple of eight still leaves us at least one away from \(1\).}
Allow at most \(b\) places after the binary point in each entry of \(Z\). With two places \(1/8\) falls between ticks. A third place lets us include it.

\plate{\Precision}

\firstnote{The ticks form a grid, \(2^{-b}\) apart. Here \(b\ge0\) and \(q\ge1\) are integers. Each tensor in the sum may have complex entries. Only the sum \(Z\) must lie on this real grid.}
To write \(1/2^q\) we needed \(b\ge q\). Now require \(b/q\) to tend to zero as \(n\) grows. Here we quadruple \(q\) and double \(b\), halving the ratio each time. In the middle row it is \(2/16=1/8\).

\plate{\FewerPlaces}

\noindent We may even make \(Z\) by adding several tensors, each made from its own wires by local linear maps. How many wire bits must at least one of them use?
 \newpage
\pdfbookmark[1]{Adding two tensors one point at a time}{blocks}
\firstnote{\TwoWiresMargin}
Let \(A\) and \(B\) alone share a bit and fix \(C\) at \(0\). This gives a tensor \(U\) with ones at \(000\) and \(110\). Instead let \(B\) and \(C\) alone share a bit and fix \(A\) at \(0\). Now \(V\) has ones at \(000\) and \(011\). Add the scores at each address. At \(000\) the two ones give a \(2\).

\plate{\TwoInputs}

\firstnote{\RankCuts\par\smallskip Each column gives the ranks for one cut.}
Cut \(U+V\) at \(A\). Read \(A\) down the back face (\(C=0\)). Cut at \(C\) and read \(C\) down the top face (\(A=0\)), from back to front. Read \(B\) across both. In each square a \(1\) lies diagonally opposite the ringed~\(2\) and the other entries are zero. Both cuts give rank two, as does the back face read with \(B\) down. So the sum needs wire ends at all three points. Yet only \(U\) has an end at \(A\) and only \(V\) at \(C\). How can we tell the two apart?

\aside{Each block has two rows, two columns and two layers. The whole array has four of each.}
Give \(U\) and \(V\) different \emph{labels}. One extra bit at each point will do. At \(A\) it selects top or bottom, at \(B\) left or right and at \(C\) back or front. Each corner now stands for a block as big as one of the cubes above.

\plate{\LabelBlocks}

\noindent Put \(U\) in block \(000\) and \(V\) in block \(111\). Fill the other six blocks with zeros. In this \emph{direct sum} \(U\oplus V\), the two blocks share no row, column or layer.

\firstnote{Read address \(000\) inside block \(111\). It holds the ringed \(1\) in \(V\). Here \(u=v=1\), so the last box gives \(2\).\par\smallskip
\credit{ATG}{OpenAI (\emph{Arithmetic tensor geometry}, proof of Corollary~1.2)} puts the summands in separate blocks and then forgets the labels.}
Pick an address inside \(U\) and find it in all eight blocks. Let \(u,v\) be its scores in \(U,V\). We get one square for each half. Add them box by box to forget the extra bit at \(C\). Then add the columns to forget the bit at \(B\), and the rows to forget the bit at \(A\).

\plate{\RemoveLabels}

\noindent These three local linear maps turn the direct sum into the ordinary sum \(U+V\). For more tensors of the same dimensions, give each block its own label shared by all three points. How much does a label add to the price?

\newpage
\pdfbookmark[1]{What one label buys}{prices}
\firstnote{Each wire costs one. The bits \(i,j\) can change independently. At the left \(C\) has just one basis vector. Adding such a point leaves the price unchanged.}
Start on the right with our two wires. Keep matching pairs at \(B\) to share one bit. Now add the two layers at \(C\) and call the result \(0\). Only the wire \(AB\) remains.

\plate{\Calibration}

\noindent The wires cost \(2\). The bit they make has \emph{price} \(3/2\). Why the difference?

\firstnote{\credit{ATG}{OpenAI (\emph{Arithmetic tensor geometry}, Theorem~1.1)} proves that pricing systems with these properties exist.}
A \emph{pricing system} prices each nonzero tensor, a wire by its length and a shared bit by the mean width. Prices add in a tensor product. Local linear maps cannot raise them, so the price bounds the wire count from below. The first whole number at least \(3/2\) is two.

\aside{Each block has the dimensions of \(T\). The two copies touch in the drawing. They share no entries.}
To see what a label adds, use the same nonzero block \(T\) for \(U\) and \(V\). Join the halves. Each dimension doubles. Of the eight blocks, how many hold \(T\)?

\plate{\TwinBlocks}

\firstnote{Each string is read at all three points. In \(01\) the label is \(0\) and the original bit is \(1\).}
Only two. Suppose \(T\) shares one bit. Put the label first, \(0\) for the back copy and \(1\) for the front. Which strings can all three points now read together?

\plate{\SharedSizes}

\noindent We get \(00,01,10,11\). Cover the first digit and each row gives back \(0,1\). We have twice as many strings and one more shared bit. The price goes from \(3/2\) to \(3\).

\firstnote{On this triangle the size \(\varphi\) is a \emph{spectral point}, a point of \href{https://doi.org/10.1515/crll.1988.384.102}{Strassen's asymptotic spectrum}. The price for size \(\varphi(T)>0\) is \(\tfrac32\log_2\varphi(T)\). Zero has price \(-\infty\).}
Each system sets the price by a \emph{size}. A larger size gives a higher price. For bits shared by all three points the size counts the possible strings. Sizes add in a direct sum. All eight blocks have the same dimensions, yet six have size zero. So \(T\oplus T\) has twice the size of \(T\).

Pair each address in \(T\) with one independent shared bit. This tensor product gives \(T\oplus T\) and adds \(3/2\) to the price. What if the blocks differ?

\newpage
\pdfbookmark[1]{Comparing two blocks}{larger}
\firstnote{Within one system a larger size gives a higher price. We need to know only which block is larger. We fix one system, but the bound we find holds in every system.}
For unequal blocks we can still put a bound on the price. Fix a pricing system. Take two nonzero blocks of the same dimensions and draw their sizes as lengths. Call the larger \(U\) and the other \(V\). They may tie. If \(U\) has price \(P\), what is the price of \(U\oplus U\)?

\plate{\DoubleSize}

\noindent The extra bit brings the price to \(P+3/2\). Now keep the first \(U\) and replace the second by \(V\). Start the second length at the same dividing line. How far does it reach?

\plate{\CompareLengths}

\firstnote{The gap is the difference in size between \(U\) and \(V\). If the sizes agree, the two lines end together.\par\smallskip
\credit{Feng}{Feng (p.~8)} works out the price bound for any number of blocks.}
The bar for \(U\oplus V\) ends no farther right than the one for \(U\oplus U\). So with unequal blocks the label adds at most \(3/2\) to the larger price \(P\).

To get \(U+V\) from \(U\oplus V\), forget the label at each point in turn. Add matching layers, then matching columns, then matching rows. Each step is a local linear map, so the price can only stay the same or fall.

\plate{\ForgetPrice}

\noindent Now add a third block \(W\), with \(U\) still the largest. One bit gives us only two labels, so take two bits. Make each of the four slots as long as the bar for \(U\). How many doublings take us from one slot to four?

\plate{\LabelAllowance}

\firstnote{For \(m\) blocks, double the number of slots until there is room for all \(m\).}
It takes two. The three bars together fit within the length of four copies of \(U\). Those four copies have price \(P+3/2+3/2\). Forgetting the labels cannot raise the price, so \(U+V+W\) has price at most \(P+3\).

Each extra label bit doubles the number of slots, adding \(3/2\) to the \emph{allowance}, our upper bound on the extra price. How much of that falls on each bit we want to share?

\newpage
\pdfbookmark[1]{Sharing the cost of a label}{divide}
\firstnote{Each wire costs one and local maps cannot raise prices. \(Y_n\) shares \(n\) bits. Two summands need one label bit whatever \(n\) is.}
To approximate \(Y_n\), add two tensors, the \emph{summands}, to make \(Z\). Allow each at most one wire bit per shared bit. The larger of their prices is at most \(n\), or one per shared bit. How much does the label add to this bound per bit?

\plate{\DivideAllowance}

\noindent One label bit raises the bound by \(3/2\) divided by \(n\). For \(n=2,4,8\) the pieces are \(3/4,3/8,3/16\). On a ruler for price per bit, start at \(1\) and lay one piece to the right. Its far end is the \emph{wire bound}. If the wires suffice, the price must lie on the dot or to its left.

\plate{\ThreeCaps}

\firstnote{The arrow shows where the price per bit can lie, up to the wire bound at the dot. The bracket measures the allowance. Doubling the length of the string halves the allowance per bit.}
The first dot lies beyond \(3/2\), the second just short of it. By the third row the whole arrow lies to the left of \(5/4\), halfway from one to \(3/2\).

Keep eight shared bits throughout the next drawing. The last row becomes our first. Lengthen the label by one bit at a time, adding \(3/16\) each time. Where does the third piece end?

\plate{\LabelPieces}

\firstnote{Round \(\log_2 m\) up to get the label length \(\ell\). The allowance per bit is \(3\ell/(2n)\).}
At \(1+9/16\), one sixteenth past \(3/2\). Three label bits tell eight summands apart. A longer label raises the bound. A longer string lowers it.

For \(m\) summands use the shortest labels of equal length that tell them apart, say \(\ell\) bits. The labels are short if \(\ell/n\) tends to zero, so the allowance per bit also tends to zero. Why short? We could put each of the \(2^n\) ones of \(Y_n\) in a separate tensor without wires. Then the labels take \(n\) bits and the allowance per bit is the whole \(3/2\).

\newpage
\setlength{\plateskip}{7pt}
\pdfbookmark[1]{One mark on the ruler}{compare}
\firstnote{Take all pricing systems for complex tensors that extend to every finite set of points in the plane. Each wire costs its length. Adding a point with just one basis vector leaves the price unchanged. These systems may disagree on \(Z\).}
For each \(n\) let \(Z\) be a sum of \(m\) tensors, each made by local linear maps from its own wires. Take short labels, so \(\ell/n\) tends to zero. Fix a rate \(c<3/2\). Could every summand use at most \(cn\) wire bits for arbitrarily long strings?

If so, choose one such large \(n\). The wire bound holds in every system. Mark each system's price for \(Z\) divided by \(n\). Slide a stop left from the bound until moving any farther would pass one of these prices.

\plate{\PriceStop}

\firstnote{We find this least upper bound afresh for each string length. Every price per bit is at or below it.}
Call that position \(p\). Mark the halfway point from \(c\) to \(3/2\). For \(c=1\) this was \(5/4\).

\plate{\WireAllowance}

\firstnote{The bracket adds \(3\ell/(2n)\) to \(c\) for the label. The solid dot belongs to the arrow.}
With short labels the bracket shrinks to zero while the distance from \(c\) to halfway stays fixed. Eventually the whole arrow lies to the left of halfway, so \(p\) does too.

Without errors \(Z=Y_n\), so every price per bit is \(3/2\), already too far to the right. What if we allow both corrections?

Write \(Y_n=Z+G+L\). \aside{Here \(b\ge0\) and \(q\ge1\) are integers. They and the number of summands may vary with \(n\). We use \credit{ATG}{OpenAI, \emph{Arithmetic tensor geometry}, Theorem~1.1 and Corollary~1.2}, without proof.} Each entry of \(G\) must be an integer multiple of \(2^q\), each entry of \(Z\) an integer multiple of \(2^{-b}\). Let \(\norm L/\norm{Y_n}\) and \(b/q\) both tend to zero. OpenAI's bound says that for any fixed mark below \(3/2\), \(p\) lies beyond it for all large enough \(n\). Choose halfway as our mark. Some price per bit must lie beyond halfway too, or we could slide the stop back there.

\plate{\ErrorOnly}

\firstnote{\credit{ATG}{OpenAI's bound} on \(p\) does not require short labels. The system giving a price beyond the mark can depend on \(n\). The open dot excludes the halfway point.}
For the same \(n\), can a vertical line through \(p\) meet both arrows?

\plate{\MeetBounds}

\firstnote{The wire bound holds in every system. One price beyond halfway is enough.}
It can't, since the arrows lie on opposite sides of halfway. So for every fixed \(c<3/2\), once \(n\) is large enough some summand needs more than \(cn\) wire bits. Even with these errors and short labels we cannot save a fixed amount below \(3/2\) wire bits per shared bit.
 \clearpage
\noindent\hbox to \linewidth{\begin{minipage}[t]{\textwidth}
    \vspace{0pt}\begingroup
\makeatletter
\patchcmd{\thebibliography}{\section*{\refname}}{\par\noindent{\Large\bfseries\refname{} and further reading}\vspace{6pt}\par\nobreak}{}{}
\renewcommand{\@biblabel}[1]{}
\renewcommand{\@openbib@code}{\setlength{\leftmargin}{1em}\setlength{\itemindent}{-1em}\setlength{\topsep}{2pt}\setlength{\partopsep}{0pt}\setlength{\itemsep}{5pt}\setlength{\parsep}{0pt}}
\makeatother
\phantomsection\pdfbookmark[1]{References}{references}

\endgroup

 \end{minipage}\hspace{\marginparsep}\begin{minipage}[t]{\marginparwidth}
    \vspace{0pt}\pdfbookmark[1]{AI Statement}{aistatement}
\noindent{\normalsize\bfseries AI Statement}\par\nobreak
\begingroup
\small\raggedright
\setlength{\baselineskip}{11.5pt}\vspace{2pt}
\noindent The text and diagrams were generated with Claude (Fable~5.2), GPT (Astra~6.3) and Gemini~4 (Carbon) under the author's direction.\par
\endgroup
 \end{minipage}\hss}\par

\Needspace{11\baselineskip}
\section*{Changelog}
\addcontentsline{toc}{section}{Changelog}
\begingroup
\small
\setlength{\parindent}{0pt}
\setlength{\parskip}{3pt plus 1pt minus .5pt}
\clubpenalty=10000\widowpenalty=10000
\newcommand{\PFcurrent}{\noindent\textbf{This revision.}\enspace\ignorespaces}
\newcommand{\PFversion}[2]{\par\Needspace{3\baselineskip}\addvspace{2pt}\noindent\textbf{Version~#1 (#2).}\enspace\ignorespaces}
\PFcurrent Added references to Ma on matching bits, Feng on counting wire ends and OpenAI on separating summands into blocks.
Page~8 gives the precision needed to write $2^{-q}$ in the example. The table on page~9 gives the ranks at all three cuts. The ruler on page~12 now shows that one label bit raises the upper bound on the price per shared bit by $3/(2n)$. Page~13 separates the conditions for OpenAI's price bound from the short labels needed for the wire count.

\PFversion{2}{21 December 2026} Revised the text and diagrams on pages~1--3, 6, 9 and~10.
The argument is unchanged.

\PFversion{1}{21 December 2026} First public version.
\par\endgroup

\small
\begin{thebibliography}{5}
\raggedright
\bibitem{ATG} OpenAI, \href{\atsource}{\emph{Arithmetic tensor geometry}}, 2026.

\bibitem{Feng} P.~Feng, Arithmetic tensor geometry and the cost of sharing information. \href{https://arxiv.org/abs/2612.21913}{arXiv:2612.21913}, 2026.

\bibitem{Euc} OpenAI, \href{\eusource}{\emph{Euclidean geometry in the asymptotic spectrum of tensors}}, 2026.

\bibitem{Book} @perelman020306, \href{https://perelmanai.github.io/atg/book.pdf}{\emph{Arithmetic Tensor Geometry Done Right}}, 2026.

\bibitem{Eto} T.~Eto, Reading OpenAI's proof of the extended Riemann hypothesis: An introduction to arithmetic tensor geometry, Hexagon preprint \href{https://hexagonmath.org/abs/2612.01637v1}{hexagon:2612.01637v1}, 2026.

\end{thebibliography}
\end{document}